\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{rangeI}{Theorem I.1}
\newtheorem*{rangeII}{Theorem II.1}
\newtheorem*{rangeIII}{Theorem III.1}
\newtheorem*{rangeIV}{Theorem IV.1}
\newtheorem*{rangeV}{Theorem V.1}
\newtheorem*{rangeVI}{Theorem VI.1}
\kiwititle{An absolute threshold for upper matching}{An absolute order threshold for the upper matching conjecture}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
For every sufficiently large $n$ and every $d$ with $2d\mid n$, the disjoint union of $n/(2d)$ copies of $K_{d,d}$ maximizes the number of matchings of each prescribed size among simple $d$-regular graphs of order $n$. The threshold on $n$ is independent of the degree and matching size. Equality for any size at least four forces the block union. We reduce any sequence of counterexamples to bounded numbers of blocks and unmatched vertices, then rule it out by compactness. The proof gives no explicit threshold.
\end{abstract}
\maketitle

\section*{Introduction}
Which regular graph has the most matchings of a prescribed size?
For each fixed degree there is an answer once the order is large
enough and divisible by twice the degree. We show that the same
lower bound on the order works even if the degree grows with it.

\begin{mainthm} There is an absolute $N$ such that for every $d\ge1$, every $n=2qd\ge N$, and every simple $d$-regular graph $G$ on $n$ vertices, the number of $k$-matchings in $G$ is at most that in $q$ disjoint copies of $K_{d,d}$, for every $0\le k\le n/2$. Equality for $k\ge4$ requires that block union. For $k=3$ equality holds precisely for triangle-free graphs, and for $k\le2$ it always holds.
\end{mainthm}

Friedland, Krop and Markström~\cite[(1.4) and the following paragraph]{ref2}
posed the matching problem. See also Carroll, Galvin and Tetali
\cite[Conjecture 1.2]{CGT} and Davies, Jenssen and Perkins
\cite[Conjecture 2]{ref1} for general graphs. Friedland, Krop and
Markström~\cite[Corollaries 2.3 and 8.3]{ref2} settled degree two and
the bipartite case for $k\le4$. After entropy estimates
\cite[Theorem 1.3]{CGT}, \cite[Theorem 1.2]{IK},
Davies, Jenssen, Perkins and Roberts~\cite[Theorem 4]{ref3} obtained
the bound up to a factor $2\sqrt n$ uniformly in all parameters.
Davies, Jenssen and Perkins~\cite[Theorem 3]{ref1} proved the bound
for $n\ge N(d)$, including strictness for $4\le k\le n/2$ unless $G$
is the block union. In Theorem~A the threshold $N$ is independent of $d$.
Our proof by contradiction along sequences gives no value for $N$. The full conjecture
for the remaining finite range of orders is open.

The proof here was posted on 15 December 2026~\cite{First}.
Mani and Mittal~\cite[Theorem 1.1]{MM} also prove the inequality
above an absolute order threshold in their preprint of 20 December,
with a Lean 4 verification. Their theorem does not include the strict inequalities.
Both proofs use Fourier inversion and reduce to bounded numbers of
blocks and vacancies. In this regime Mani and Mittal use entropy and an
expansion over changed edges. Part VII here compares limiting vacancy profiles.
Neither proof gives an explicit threshold. Theorem numbers for works
with arXiv links refer to those versions.

\subsection*{Organization}
The obstacle is a matching close to perfect in a graph of degree
comparable to its order. For small matchings we use deletion
directly (Part I). For larger ones an occupancy comparison
controls the matching polynomial on the positive axis. Part II
transfers this information to individual coefficients when the
tilted variance is large. Parts III and IV narrow the remaining
range by measuring the discrepancy from a disjoint union of blocks. We use these discrepancy estimates again in Part VI.
Part V treats sparse changes to that union. Part VI reduces any
remaining counterexample sequence to a fixed number of blocks
and a fixed positive number of vacancies. Part VII rules this out
by comparing the limiting vacancy profiles.

Equation and section numbers are local to each part. Except for
Part I we assume divisibility by $2d$ throughout. We can take
$d\ge2$ since a $1$-regular graph is already a union of blocks.

\Needspace{10\baselineskip}
\section*{Part I. Deletion and the initial range}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

Let $G$ be a finite simple $d$-regular graph on $n$ vertices, $d\ge2$. Write $m_t(G)$ for its number of matchings of size $t$, and
\[
 B_d(z)=\sum_{j=0}^d\binom dj^2 j!\,z^j .
\]
\begin{rangeI}
For integers
\[
 0\le k\le 1+\frac{nd}{2(6d-5)}
 \tag{1}
\]
we have
\[
 m_k(G)\le [z^k]\, B_d(z)^{n/(2d)} .
 \tag{2}
\]
The power on the right is the formal expansion at zero. When $2d\mid n$ it counts matchings in $n/(2d)$ copies of $K_{d,d}$. In particular the range includes all $k\le 1+n/12$, uniformly in $d$, with no lower bound on $n$.

Equality in (2) holds for all graphs for $k\le2$, for exactly the triangle-free graphs for $k=3$, and for exactly the unions of $K_{d,d}$ for $k\ge4$ in range.
\end{rangeI}
For $d=1$ the graph itself is a union of $K_{1,1}$ and the comparison is automatic at every size.

Friedland, Krop and Markström, (1.4) and the following paragraph~\cite{ref2} state the bipartite conjecture and its extension to nonbipartite graphs. The divisible-order general-graph formulation appears as Davies, Jenssen and Perkins, Conjecture 2~\cite{ref1}. Their Theorem 3 proves every size once $n\ge N(d)$, and their Theorem 7 gives $k\le\varepsilon(d,4)n$ without that cutoff. Here the size fraction is absolute and explicit, and (2) does not require divisibility. For nondivisible orders we give only an upper bound. Compare the different bipartite conjecture in~\cite[(6.2)]{ref2}. The perspective of dual constraints on local matching data is inspired by Davies, Jenssen, Perkins and Roberts, §7~\cite{ref3}, who prove occupancy and evaluated partition-function bounds.

\section{Deletion and local test functions}

Write $M=n/2$ (not necessarily integral) and $D=d-1$. For a matching $J$, the free graph is induced by all vertices not covered by $J$. Let $r_J(u)$ be the degree of a free vertex $u$ in this graph. For a function $F$ on $\{0,\ldots,d\}$ write
\[
 A_t(F)=\sum_{\substack{J\text{ matching}\\ |J|=t}}\ \sum_{u\text{ free}} F(r_J(u)).
\]
Then $A_t(1)=2(M-t)m_t$ and $A_{t-1}(r)=2t\,m_t$ for $t\ge1$, the latter by marking and orienting one edge and deleting it. Here $r$ denotes the identity function.

For any nonincreasing $h$ on $\{0,\ldots,D\}$ and $t\ge1$,
\[
 A_t((d-r)h(r))\ \ge\ A_{t-1}(r(r-1)h(r-1)).
 \tag{3}
\]
Terms with zero prefactor need no evaluation outside the domain. To prove this, count each free $u$ once per covered neighbor $v$, weighted by $h(r_J(u))$. Delete the matching edge $vw$ covering that neighbor. Conversely, in the new free graph at size $t-1$, choose an oriented edge $uv$ and a neighbor $w\ne u$ of $v$. Adding $vw$ leaves $u$ with degree $r_u-1-\mathbf 1_{\{uw\in E(G)\}}$, where $r_u,r_v$ refer to the free graph before the addition. Its weight is at least $h(r_u-1)$. Thus the contribution per unoriented free edge $uv$ is at least
\[
 (r_v-1)h(r_u-1)+(r_u-1)h(r_v-1)
 \ \ge\ (r_u-1)h(r_u-1)+(r_v-1)h(r_v-1).
\]
The second inequality is monotonicity of $h$. Summing proves (3). Both inequalities are equalities on unions of $K_{d,d}$: each free graph is a union of balanced complete bipartite graphs and has no triangles.

Fix $k\ge2$ and put $L=k-1$. Set $F_L(r)=r$ and recurse for $t=L,L-1,\ldots,1$ by
\[
 h_t(r)=\frac{F_t(d)-F_t(r)}{d-r}\quad(0\le r\le D),\qquad
 F_{t-1}(r)=\frac{M-t}{t}F_t(d)\,r-r(r-1)h_t(r-1).
 \tag{4}
\]
The second term is zero at $r=0$. Whenever $h_t$ is nonincreasing, substitution into (3) gives $A_t(F_t)\le A_{t-1}(F_{t-1})$. Thus, if all these tests are nonincreasing,
\[
 2k\,m_k=A_L(F_L)\le A_0(F_0)=n F_0(d).
 \tag{5}
\]
The bound equals $2k[z^k]B_d(z)^{n/(2d)}$: for fixed $k,d$, both sides of this identity are polynomials in $n$, and equality holds at every positive multiple of $2d$ by the exact deletion count on the union of complete bipartite blocks. This identity does not require monotonicity at those multiples, since both local comparisons are then identities for any test.

\section{A positive operator for divided differences}

Since $F_t(0)=0$, put
\[
 C_t=d(M-t)/t,\qquad a_t=C_t h_t(0),\qquad a_{L+1}=1.
\]
Subtraction in (4) gives $h_L=1$ and $h_{t-1}=a_t\,1-T h_t$, where
\[
 (Th)(r)=\frac{d(d-1)h(D)-r(r-1)h(r-1)}{d-r}\quad(0\le r\le D).
\]
The expression $h_0$ is optional. Write $p_\ell=T^\ell 1$ and $\Delta f(r)=f(r+1)-f(r)$ for $0\le r<D$. The needed kernel estimate is
\[
 0\le \Delta p_{\ell+1}(r)\le 4D\,\Delta p_\ell(r)
 \qquad(\ell\ge1).
 \tag{6}
\]
Also $p_1(r)=D+r$ and $\Delta p_2(r)=2D+2r<4D$.

Here is a proof of (6). Expand in the basis $b_i(r)=\binom ri/\binom Di$, $0\le i\le D$, and write
\[
 p_\ell(r)=D^\ell\sum_{i=0}^D y_i^{(\ell)}b_i(r).
\]
The coefficient vectors start at $y^{(0)}=e_0$ and evolve by $y^{(\ell+1)}=P y^{(\ell)}$, where
\[
 (P y)_i=\sum_{j\ge i}y_j+w_i y_{i-1},\qquad
 w_i=1-\frac{i-1}{D}\quad (1\le i\le D).
 \tag{7}
\]
At $i=0$ omit the last term. Indeed
\[
 T b_j=D\sum_{i=0}^j b_i+(D-j)b_{j+1},
\]
with the last term omitted for $j=D$. This follows upon multiplying by $d-r$ and using $r b_i=i b_i+(D-i)b_{i+1}$, with the same endpoint convention, and $r b_j(r-1)=(r-j)b_j(r)$. In particular every coefficient is nonnegative.

Every two-row, two-column minor of $P$ in increasing order is nonnegative. Each row consists of zeros, a possible single entry in $[0,1]$, then ones; the transition moves one position to the right in successive rows. More explicitly, in two distinct rows every column where the later row is nonzero has a one in the earlier row. Consequently, if nonnegative vectors $a,b$ satisfy $a_i b_j\ge a_j b_i$ for $i<j$, the same holds for $Pa,Pb$, by expanding the two-row determinant in pairs of columns. Starting with $e_0,Pe_0$, it follows that $y^{(\ell)}, y^{(\ell+1)}$ have this property for every $\ell$.

For $i\ge1$ we have $\Delta b_i(r)=(i/D)\binom r{i-1}/\binom{D-1}{i-1}$. The binomial ratio is nonincreasing in $i$ and equals one at $r=D-1$. Therefore
\[
 \frac{\Delta p_{\ell+1}(r)}{D\Delta p_\ell(r)}
 \le\frac{S_{\ell+1}}{S_\ell},\qquad
 S_\ell=\sum_i i y_i^{(\ell)} \qquad(\ell\ge1).
 \tag{8}
\]
This is the preceding two-vector comparison after cross-multiplication and grouping pairs of indices; denominators are positive since $y_1^{(\ell)}>0$.

\section{The Catalan comparison}

Compare (7) with the infinite matrix obtained by setting every $w_i=1$. Its iterates on $e_0$ are
\[
 z_i^{(\ell)}=\frac{i+1}{\ell+1}\binom{2\ell-i}{\ell}\quad(0\le i\le\ell),
 \qquad z_i^{(\ell)}=0\quad(i>\ell).
\]
Indeed $z_0^{(\ell+1)}=z_1^{(\ell+1)}$ and $z_i^{(\ell+1)}-z_{i+1}^{(\ell+1)}=z_{i-1}^{(\ell)}$ for $i\ge1$, as follows by substitution. Their successive nonzero ratios are $\frac{i+2}{i+1}\frac{\ell-i}{2\ell-i}$, decreasing in $i$.

We claim that $y_i^{(\ell)}/z_i^{(\ell)}$ is nonincreasing on $0\le i\le\ell$, extending $y$ by zero above $D$. This holds initially. For the induction, extend $P$ to all indices with $w_i=\max(0,1-(i-1)/D)$. The two-row comparison just proved shows that $(Py)_i/(Pz)_i$ is nonincreasing wherever defined, since $y_i/z_i$ is nonincreasing. The other factor in the new ratio is
\[
 \frac{(Pz)_i}{z_i^{(\ell+1)}}=
 1-(1-w_i)\frac{z_{i-1}^{(\ell)}}{\sum_{j\ge i-1} z_j^{(\ell)}}\qquad(1\le i\le \ell+1),
\]
and at $i=0$ it is one. This too is nonincreasing: the fraction is nondecreasing because its reciprocal is a sum of products of the nonincreasing successive ratios of $z^{(\ell)}$, with fewer terms as the starting index increases. Multiplying proves the claim; a vanishing $(Pz)_i$ occurs only at the final index and there $Py$ vanishes as well.

From (7), $S_{\ell+1}\le\sum_j\binom{j+2}{2}y_j^{(\ell)}$. Put $c_j=\binom{j+2}{2}-4j$. For $\ell\ge1$, the $j=0,1$ terms in $\sum c_jy_j^{(\ell)}$ cancel since $y_0^{(\ell)}=y_1^{(\ell)}$. The same holds for $z$. The remaining $c_j$ are negative for $2\le j\le4$ and positive for $j\ge5$. By the ratio comparison, it suffices to show $\sum c_jz_j^{(\ell)}\le0$: when $\ell\ge5$ compare all the ratios with $y_4^{(\ell)}/z_4^{(\ell)}$, and when $\ell<5$ there are no positive terms left.

For the unrestricted recursion write $Z_\ell=\sum i z_i^{(\ell)}$ and $\mathrm{Cat}_j=\binom{2j}{j}/(j+1)$. We have $\sum_i z_i^{(\ell)}=z_0^{(\ell+1)}=\mathrm{Cat}_{\ell+1}$. Summing the recursion in both indices gives
\[
 Z_\ell=\mathrm{Cat}_{\ell+2}-2\mathrm{Cat}_{\ell+1}
       =\frac{2\ell}{\ell+3}\mathrm{Cat}_{\ell+1}.
\]
Thus $\sum c_j z_j^{(\ell)}=Z_{\ell+1}-4 Z_\ell\le0$, since
\[
 \frac{Z_{\ell+1}}{Z_\ell}
   =\frac{(4\ell+6)(\ell+1)}{\ell(\ell+4)}\le4\qquad (\ell\ge1).
\]
This proves $S_{\ell+1}\le4S_\ell$, completing (6) by (8).

\section{Applying the kernel estimate}

In range (1), $C_t\ge5D$ for $1\le t\le L$, and the $C_t$ decrease as $t$ increases. We prove backwards that the $h_t$ are nonincreasing with positive value at zero, and that $a_t\ge4D a_{t+1}>0$. This is immediate at $t=L$.

For $t<L$, assume the assertions at all larger indices. Iterating the recursion yields
\[
 h_t=\sum_{i=0}^{L-t}(-1)^i a_{t+1+i}p_i .
\]
In its forward difference the constant term disappears and each negative odd-index term dominates the following positive term by (6) and the inductive ratios. An unpaired final odd term is nonpositive. The first pair gives strict decrease by $\Delta p_1=1$ and $\Delta p_2<4D$, and the first negative term alone does so if $L-t=1$. Finally
\[
 h_t(0)=a_{t+1}-D h_{t+1}(D)
 \ge a_{t+1}(1-D/C_{t+1})>0,\qquad
 a_t\ge (C_{t+1}-D)a_{t+1}\ge4D a_{t+1}.
\]
This closes the induction. Formula (5) proves (2). The cases $k=0,1$ follow by counting the empty matching and the edges directly.

If $k=2$ the sole test is constant, so equality always holds. For $k\ge3$, $h_1$ is strictly decreasing and any triangle gives strictness in (3) at $t=1$. At $k=3$ the only other test is constant, and the free graph before adding the first edge is regular, proving the equality characterization there. For $k\ge4$, $h_2$ is also strictly decreasing. Any connected triangle-free component which is not complete bipartite contains an induced path $u v w x$ of length three: otherwise the component has diameter at most two by shortest paths, and for any vertex every vertex at distance two must be adjacent to all its neighbors (a missing edge would give such a path). Triangle-freeness then makes the two classes independent. Given the path, after choosing $uv$ the free edge $wx$ has free endpoint degrees $d-1,d$. This gives strictness in the second comparison in (3) at $t=2$. Regularity forces each complete bipartite component to be $K_{d,d}$, as required.

\Needspace{10\baselineskip}
\section*{Part II. Transfer from the positive axis}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

Let $G$ be a simple $d$-regular graph on $n=2M$ vertices, $d\ge2$, \emph{$2d\mid n$}. Put
\[
 P(z)=\sum_{j\ge0}m_j(G)z^j,\qquad
 B_d(z)=\sum_{j=0}^d \binom dj^2j!z^j,\qquad Q(z)=B_d(z)^{M/d}.
\]
Here $m_j$ counts matchings of size $j$, so $Q$ is the matching generating polynomial of the union of $M/d$ complete bipartite blocks $K_{d,d}$.

\begin{rangeII} There is an absolute constant $C$ such that
\[
 [z^k]P(z)\le [z^k]Q(z)\qquad
 (0\le k\le M-C\log^4(2+n)).
 \tag{1}
\]
In this range equality is universal for $k\le2$, equivalent to triangle-freeness for $k=3$, and equivalent to $G$ being the block union for $k\ge4$. The perfect endpoint $k=M$ follows from Brègman's bound in the bipartite case and the Kahn--Lovász bound in general~\cite{AF}. The intervening window is \emph{not} covered here. All logarithms are natural.
\end{rangeII}

The estimate of Part I covers $k\le1+n/12$. We now transfer an occupancy inequality to coefficients with tilted variance at least order $\log^4 n$, uniformly in $d$. \emph{Divisibility is essential to the application of this argument as written:} no global coefficient contour for fractional powers is used.

Davies, Jenssen and Perkins, Theorem 3~\cite{ref1} prove all sizes for $n\ge N(d)$. Davies, Jenssen, Perkins and Roberts, Theorem 5~\cite{ref4} use stability and local limit estimates in the range $k>\varepsilon n$, $n\ge N(d,\varepsilon)$. The point in (1) is uniformity in the degree even when $d$ is comparable to $n$. The starting occupancy inequality is due to Davies, Jenssen, Perkins and Roberts, Theorem 3~\cite{ref3}. We include a derivation using the deletion test from Part I.

\section{Real zeros and tilted laws}

For any finite simple graph $H$, its matching generating polynomial has only negative real zeros (Heilmann--Lieb~\cite{HL}). Here is a short proof. Put $\mu_H(t)=\sum_j(-1)^j m_j(H)t^{|V(H)|-2j}$. For $\Im t>0$, recursively
\[
 R_v(H)=\frac{\mu_H(t)}{\mu_{H-v}(t)}
       =t-\sum_{u\sim v}\frac{1}{R_u(H-v)}.
\]
The recursion partitions matchings according to the edge, if any, covering $v$. Starting with the empty graph's polynomial one, induction shows that every such ratio has positive imaginary part and every polynomial in the recursion is nonzero. Conjugation shows all zeros are real, which proves the claim by the substitution $z=-1/t^2$.

For a generating polynomial $F=P$ or $Q$, at real $x>0$ let $X_F$ have probabilities $[z^j]F\,x^j/F(x)$ at $j$. Write $\mu_F(x)$ and $V_F(x)$ for its mean and variance. The normalized generating function is
\[
 \frac{F(xu)}{F(x)}=\prod_i(1-p_i+p_i u),\qquad 0<p_i<1.
\]
Thus $X_F$ is a sum of independent Bernoulli variables. In log fugacity $b=\log x$, the first two derivatives of $\log F(e^b)$ are $\mu_F,V_F$, and the third derivative is $\sum_i p_i(1-p_i)(1-2p_i)$. In particular
\[
 e^{-|t|}V_F(x)\le V_F(xe^t)\le e^{|t|}V_F(x). \tag{2}
\]

\section{Monotonicity and a uniform initial discrepancy}

We use $\mu_P(x)\le\mu_Q(x)$ for all $x>0$. To derive it, recall $A_t$ and the deletion inequality (3) of Part I. For fixed $x>0$, solve on $0\le i\le d-1$
\[
 (1+2xi)h_i+(d-i-1)(h_i-h_{i+1})+xi(i-1)(h_i-h_{i-1})=1,
\]
omitting terms with zero multiplier. This real linear system is strictly diagonally dominant, and its solution is positive by considering a minimum. For $g_i=h_i-h_{i+1}$ subtraction of successive equations yields
\[
 (2+4xi)g_i+(d-i-2)(g_i-g_{i+1})+xi(i-1)(g_i-g_{i-1})=2x h_{i+1}
 \quad(0\le i\le d-2).
\]
Hence $g_i>0$ by the same minimum argument. With $c=d h_0$, the original system telescopes to
\[
 (d-r)h_r-xr(r-1)h_{r-1}=c-r\quad(0\le r\le d).
\]
Multiply the deletion inequality by $x^t$ and sum over $t\ge1$. The left side at $t=0$ vanishes because the graph is regular. Using $\sum_t x^t A_t(1)=nP-2xP'$ and $\sum_t x^t A_t(r)=2P'$ gives
\[
 n c P(x)-2(1+xc)P'(x)\ge0.
\]
The same expression with $Q$ is zero by exactness of the deletion count on the block union. This proves the required occupancy comparison, hence $D(x)=\log Q(x)-\log P(x)$ is nonnegative and nondecreasing on the positive real axis.

We may assume $G$ is not the block union and $n$ sufficiently large. By Part I the first discrepancy occurs at $j=3$ or $4$ and is an integer at least one. At $x_0=n^{-12}$, each coefficient of either polynomial in degree $i$ is at most $n^{2i}$, so the absolute tail of their difference above $j$ is at most
\[
 \sum_{i>j}(n^2x_0)^i\le 2n^{-10(j+1)}\le \tfrac12 x_0^j .
\]
Here the bound on each difference uses nonnegativity of both coefficients. Also $Q(x_0)\le2$. Therefore
\[
 D(x)\ge D(x_0)\ge \frac{Q(x_0)-P(x_0)}{Q(x_0)}\ge n^{-50}\qquad(x\ge x_0).
 \tag{3}
\]

\section{A quantitative transfer lemma}

We prove the following general fact. Let $P,Q$ be polynomials with positive constant terms and only negative real zeros, of degrees at most $n$. Assume $D=\log Q-\log P$ is nonnegative and nondecreasing on the positive real axis. Fix $A>0$, and suppose $x>0$ satisfies
\[
 k=\mu_Q(x)\in\mathbb Z,\qquad V=V_Q(x)\ge C_A\log^4(2+n),\qquad D_0=D(x)\ge n^{-A}.
\]
Then $[z^k]P<[z^k]Q$ for an absolute choice of $C_A$ depending only on $A$. More precisely, when $D_0\le2\log V$,
\[
 \frac{[z^k]\,(Q-P)}{[z^k]Q}
  =(1-e^{-D_0})\left(1+O_A\!\left(\frac{\log^2(2+n)}{\sqrt V}\right)\right).
 \tag{4}
\]
In this lemma the assertions are for $C_A$ sufficiently large. Constants below may be enlarged to handle bounded $n$, since $V\le n/4$.

First,
\[
 \Pr(X_Q=k)\gg V^{-1/2}.
 \tag{5}
\]
Indeed the probability sequence is positive on its support and log-concave by real-rootedness and Newton's inequalities. Concavity of the piecewise-linear interpolation of the log probabilities at their integer mean gives $\log\Pr(X_Q=k)\ge -\operatorname{Ent}(X_Q)$, using natural-log entropy. By comparison with the probability mass proportional to $\exp(-(j-k)^2/(2V))$ on the integers and nonnegativity of relative entropy,
\[
 \operatorname{Ent}(X_Q)\le \tfrac12+\log\sum_{j\in\mathbb Z}e^{-(j-k)^2/(2V)}
 \le \tfrac12+\log(1+\sqrt{2\pi V}).
\]
This proves (5). If $D_0>2\log V$, the desired strict bound now follows from $P(x)/Q(x)<V^{-2}$ and the trivial upper bound one on $\Pr(X_P=k)$.

Suppose henceforth $D_0\le2\log V$. Then $V_P(x)\ge V/2$. Otherwise, for $-\frac18\le t\le0$, by (2) the second derivative of $D(xe^t)$ in $t$ is at least $(e^{-1/8}-e^{1/8}/2)V$. The first derivative and the function are nonnegative there; integrating twice forces $D_0\gg V$, impossible for large $V$.

For $|w|<1$ use the analytic logarithm
\[
 \mathcal D(w)=D_0+\sum_i\log(1+p_i^Qw)-\sum_i\log(1+p_i^Pw),
\]
where the Bernoulli parameters are at $x$. This is $D(x(1+w))$ on the real interval. Its Taylor coefficients beyond degree zero are bounded in absolute value by $n$ since each is a difference of two sums of powers in $[0,1]$ divided by its degree. For $J=\lceil(A+5)\log_2(2+n)\rceil$, the truncation $T_J$ has error at most $D_0 n^{-3}$ on $|w|\le1/2$. On the real segment $[-1/2,0]$, monotonicity gives $0\le\mathcal D\le D_0$, so $\|T_J\|_\infty\le2D_0$ there. Iterating Markov's polynomial derivative inequality on this segment gives $\|T_J^{(i)}\|_\infty\le2D_0(4J^2)^i$. Taylor expansion at the endpoint zero now proves
\[
 \frac{|\mathcal D(w)-D_0|}{D_0}\le
  2(e^{4J^2|w|}-1)+n^{-3}\qquad(|w|\le1/2).
 \tag{6}
\]

Let $\phi_F(\theta)=F(xe^{i\theta})/F(x)$ and $r=P(x)/Q(x)=e^{-D_0}$. For $|\theta|\le\pi$, both $|\phi_F(\theta)|\le e^{-c V\theta^2}$ for an absolute $c>0$. This follows from $|1-p+pe^{i\theta}|^2=1-4p(1-p)\sin^2(\theta/2)$, the variance comparison and $\sin(|\theta|/2)\ge|\theta|/\pi$. When $|\theta|\le1/2$, set $w=e^{i\theta}-1$. Then $\phi_P=\phi_Q e^{D_0-\mathcal D(w)}$, so integrating between the two exponentials yields
\[
 |r(\phi_Q-\phi_P)|
 \le r |\mathcal D(w)-D_0|
       \int_0^1 |\phi_Q|^{1-v}|\phi_P|^v\,dv
 \le (1-r)\frac{|\mathcal D(w)-D_0|}{D_0}e^{-cV\theta^2}.
 \tag{7}
\]
The last step uses $rD_0\le1-r$.

By (6)–(7) the integral of this error over $|\theta|\le1/2$ is
\[
 O\!\left((1-r)V^{-1/2}
      (J^2/\sqrt V+n^{-3})\right).
\]
Indeed substitute $s=\theta\sqrt V$, use $|w|\le|\theta|$, and integrate $(e^{4J^2|s|/\sqrt V}-1)e^{-cs^2}$, which is $O(J^2/\sqrt V)$ for $J^2/\sqrt V\le1$. On the complementary arc the error is $O(e^{-cV/4})$, absorbed by the same bound because $1-r\gg n^{-A}$ and $V\ge C_A\log^4(2+n)$. Fourier inversion applied to
\[
 \phi_Q-r\phi_P=(1-r)\phi_Q+r(\phi_Q-\phi_P)
\]
and division by (5) give (4). Choosing $C_A$ large enough makes its relative error less than one, proving strict comparison.

\section{Variance of the complete bipartite block}

For $0<k<M$, choose the unique tilt $x>0$ with $\mu_Q(x)=k$. This exists by strict positivity of the variance and the endpoint limits of the tilted mean. Since $\mu_Q(x)\le xQ'(0)=xnd/2$, we have $x\ge2/n^2$ and (3) applies.

In one tilted block let $J$ count the unmatched vertices on one side. Write $\mu=\mathbb E J$ and $\sigma^2=\operatorname{Var}J$. Its probabilities $p_j$ satisfy $j^2p_j=(d-j+1)p_{j-1}/x$ for $1\le j\le d$ by the formula for $B_d$. Summation, also after multiplying by $j$, gives
\[
 \mathbb E J^2=(d-\mu)/x,\qquad
 \operatorname{Cov}(J^2,J)=(d-\mu-\sigma^2)/x.
\]
The count $J$ is itself a sum of independent Bernoulli variables, by complementing those for the matching size. Thus its third central moment is at most $\sigma^2$, and $\operatorname{Cov}(J^2,J)\le(2\mu+1)\sigma^2$. Since $\mathbb E J^2\ge\max(\mu,\mu^2)$,
\[
 \sigma^2\ge\frac{d-\mu}{1+x(2\mu+1)}
 \ge\frac{\mu(d-\mu)}{3d}.
\]
Using the $M/d$ independent blocks and $\mu=d(1-k/M)$ proves
\[
 V_Q(x)\ge \frac{k(M-k)}{3M}\ge\frac16\min(k,M-k).
\]

For $k>1+n/12$ in (1), this is at least $C_{50}\log^4(2+n)$ by taking $C$ sufficiently large (the existence of such a $k$ implies $n/2\ge C\log^4(2+n)$). Apply §3 with $A=50$. The remaining values $k\le1+n/12$ follow from Part I. This proves (1), including strictness. For the perfect endpoint alone, the occupancy comparison implies $P(x)\le Q(x)$ for all $x>0$, so dividing by $x^M$ and passing to infinity also gives its classical coefficient inequality.

\Needspace{10\baselineskip}
\section*{Part III. A cubic threshold}
\setcounter{section}{0}
\renewcommand{\theHsection}{III.\arabic{section}}
\renewcommand{\thesection}{III.\arabic{section}}

Let $d\ge2$ and $n=2M$ be divisible by $2d$. Let $G$ be any simple $d$-regular graph on $n$ vertices. As before write $P$ for its matching generating polynomial and $Q=B_d^{M/d}$ for that of the block union. \begin{rangeIII}
For absolute constants $C,C'>0$,
\[
 [z^k]P\le [z^k]Q
 \quad\text{if}\quad
 0\le k\le M-C\log^4(2+d^3/n)
 \quad\text{or}\quad
 \big(n\ge C'd^3\ \text{and}\ 0\le k\le M\big).
 \tag{1}
\]
More explicitly, $n\ge C'd^3$ suffices for \emph{all} sizes. In the asserted ranges, equality for $k\ge4$ is equivalent to $G$ being the block union. The smaller matching sizes are as in Part I.
\end{rangeIII}
For $d=1$ all graphs are block unions.

Davies, Jenssen and Perkins, Theorem 3~\cite{ref1} prove the all-size conclusion for $n\ge N(d)$. The point here is an absolute cubic order threshold and a uniform estimate below that threshold. The perfect endpoint alone is classical. This step leaves open part of the near-perfect regime for $n<C'd^3$.

\section{A degree-explicit discrepancy at activity inversely proportional to the degree}

Write $r$ for the number of vertices of $G$ outside components isomorphic to $K_{d,d}$, and suppose $r>0$. We show for some absolute $\eta>0$ that
\[
 D(x):=\log Q(x)-\log P(x)\ \ge\ \eta r/d^3
 \qquad\left(x\ge\frac1{6d}\right).
 \tag{2}
\]
By the occupancy inequality in §2 of Part II, $D$ is nonnegative and nondecreasing. Work first in $1/(12d)\le x\le1/(6d)$.

Let $J$ be a random matching weighted proportionally to $x^{|J|}$ and $H$ its free graph. Write $r_u$ for degrees in $H$, and $T(H)$ for its number of triangles. The tests of §2 of Part II satisfy $3/4\le h_i\le1$ and $g_i=h_i-h_{i+1}\ge x/2$: apply the minimum and maximum arguments to the two displayed systems there, using $xd\le1/6$. Thus $c=d h_0\le d$. Retaining the slack of the two local comparisons in (3) of Part I gives
\[
 xD'(x)\ \ge\
 \frac{x^3}{4(1+cx)}\ \mathbb E
 \left[\sum_{uv\in E(H)}(r_u-r_v)^2+6T(H)\right].
 \tag{3}
\]
Indeed each oriented triangle in the free graph before adding an edge contributes at least $x/2$ to the first comparison, and each unoriented edge contributes at least $(x/2)(r_u-r_v)^2$ to the second. In the generating-function sum there is a further factor $x$ for the added edge. The resulting slack is $nc-2(1+xc)P'/P$ after division by $P(x)$, which equals $2(1+xc)D'(x)$.

For any graph of maximum degree at most $d$ in this measure, a specified set of $b$ vertices is free with probability at least $(1+dx)^{-b}$: successively delete these vertices and use $P_F/P_{F-v}\le1+dx$ by conditioning on the edge covering $v$. In particular $\mathbb E T(H)\ge T(G)/2$.

\subsection{An edge-toggle estimate}

Fix an edge $uv$ of $G$ and condition on $u,v$ being free, leaving a matching on $F=G-\{u,v\}$. Set $\sigma_a=\mathbf1_{\{a\sim u\}}-\mathbf1_{\{a\sim v\}}$ for $a\in V(F)$ and $w_{ab}=\sigma_a+\sigma_b$ for $ab\in E(F)$. Regularity gives $\sum_a\sigma_a=0$. With $X_e=\mathbf1_{\{e\in J\}}$, one has
\[
 r_u-r_v=-Y,\qquad Y=\sum_{e\in E(F)} w_e X_e.
\]
Write $U_e$ for the indicator that both endpoints of $e$ are free in $F$, and $Z_e=X_e-xU_e$. For any function $f$ depending only on matching indicators other than $X_e$, $\mathbb E(Z_e f)=0$ by pairing a matching in which the endpoints are free with the same matching plus $e$. Also $\Pr(X_e=1)=x\Pr(U_e=1)\ge x/2$. Thus for $Z=\sum_e w_e Z_e$,
\[
 \mathbb E(YZ)=\sum_e w_e^2\Pr(X_e=1)\ge (x/2)\sum_e w_e^2.
\]
Distinct disjoint edges have $\mathbb E Z_e Z_f=0$ by the pairing. For distinct incident edges the absolute value is at most $x^2$, since simultaneous inclusion and each mixed inclusion/free event are impossible. The diagonal second moments are at most $x+x^2$. Each edge has at most $2(d-1)$ neighbors, so $2|w_e w_f|\le w_e^2+w_f^2$ gives
\[
 \mathbb E Z^2\le (x+(2d-1)x^2)\sum_e w_e^2\le 2x\sum_e w_e^2.
\]
By Cauchy–Schwarz, $\mathbb E Y^2\ge(x/8)\sum_e w_e^2$, also valid for the zero vector. Undo the conditioning, using $\Pr(u,v\text{ free})\ge1/2$, and sum over the original edges. We obtain
\[
 \mathbb E\sum_{uv\in E(H)}(r_u-r_v)^2\ge(x/16)W,
 \qquad W=\sum_{uv\in E(G)}\sum_{e\in E(G-\{u,v\})} w_e(uv)^2.
 \tag{4}
\]

\subsection{Counting witnesses}

Every vertex $a$ outside block components either lies in a triangle or is internal to at least $d-1$ induced paths of length three of the form $b,a,v,w$. Indeed suppose $a$ is in no triangle. Some distance-two vertex $w$ must have $1\le j=|N(a)\cap N(w)|\le d-1$: if not, every distance-two vertex has neighborhood $N(a)$, and any neighbor of $a$ then has as neighborhood exactly $a$ together with all distance-two vertices. This gives a block component. For such $w$, choose $v\in N(a)\cap N(w)$ and $b\in N(a)\setminus N(w)$. These $j(d-j)\ge d-1$ paths are induced since $a$ is in no triangle. Each contributes one to $W$ at the pair of edges $vw,ba$. A pair of such edges with the first designated as the free edge can be counted for at most two choices of the internal vertex $a$ on the other edge; for fixed $a$, adjacency distinguishes $v$ from $w$. It follows that
\[
 r\le 3T(G)+2W/(d-1),\qquad dT(G)+W\ge dr/4.
\]
By (3)–(4), $xD'(x)\gg (dT(G)+W)/d^4\gg r/d^3$ on the chosen interval. Integration over a factor of two and monotonicity prove (2); the displayed bounds allow, for instance, $\eta=10^{-8}$.

\section{Transfer using only the exceptional components}

Let $1+n/12<k<M$, write $s=M-k$, and tilt at $x$ with $\mu_Q(x)=k$. As $\mu_Q(x)\le xnd/2$, $x\ge1/(6d)$. Put $V=V_Q(x)$ and $D_0=D(x)$. By the block variance estimate of §4 of Part II and the Bernoulli interpretation,
\[
 s/18\le V\le s.
 \tag{5}
\]
Indeed $k/M>1/6$. In what follows, let $B=d^3/n$, and assume $s\ge C\log^4(2+B)$ for a sufficiently large absolute $C$.

Factor out the common block polynomial, writing $Q=Q_g Q_b$, $P=Q_g P_b$, with $Q_b=B_d^{r/(2d)}$. Put $m=r/2$. For the two exceptional tilted polynomials define their mean vacancies
\[
 v=m-\mu_{Q_b}(x)=sr/n,\qquad u=m-\mu_{P_b}(x).
\]
We have
\[
 u\le2v+D_0/\log 2,\qquad v/D_0\le s B/\eta.
 \tag{6}
\]
The second bound follows from (2). For the first, on $[x/2,x]$ the $P_b$ mean vacancies are at least $u$, and those of $Q_b$ at most $2v$, since each Bernoulli vacancy probability is of the form $1/(1+\lambda x)$. Integrate the difference of these two means in log fugacity, using $D(x/2)\ge0$.

We record the changes to Part II, §3. Its central probability bound (5), the trivial comparison if $D_0>2\log V$, and the variance comparison $V_P(x)\ge V/2$ otherwise are unchanged. Assume henceforth $D_0\le2\log V$.

For $\mathcal D(w)=\log Q(x(1+w))-\log P(x(1+w))$, defined analytically near zero as there, all nonconstant Taylor coefficients are bounded by $u+v$. Indeed the common factors cancel. Pad both exceptional Bernoulli lists to length $m$ with zero parameters; in degree $j\ge1$, subtract the equal contributions of $m$ ones to the power sums and use $1-p^j\le j(1-p)$. By (6) the coefficients are therefore $O(D_0(1+sB))$. Choose an integer
\[
 J=\big\lceil C_1(\log(2+s)+\log(2+B))\big\rceil
\]
with $C_1$ a sufficiently large absolute constant. The tail after degree $J$ on $|w|\le1/2$ is at most $D_0 s^{-3}$. The Markov estimate (6) of Part II follows with $s^{-3}$ replacing $n^{-3}$. Consequently the central Fourier arc contributes a relative error of order $J^2/\sqrt V+s^{-3}$ against the positive main term $(1-e^{-D_0})\Pr(X_Q=k)$. This can be made arbitrarily small by increasing $C$, by (5) and $s\ge C\log^4(2+B)$.

On the complementary arc $1/2\le|\theta|\le\pi$ we must retain the factor $1-e^{-D_0}$ even when $n$ is arbitrarily large in terms of $s$. Use the same notation $\phi_F$ for tilted characteristic functions as in Part II.

\begin{itemize}
\item If $r>n/2$, then $D_0\ge\eta/(2B)$, so the earlier exponential estimate for $e^{-D_0}|\phi_Q-\phi_P|$, divided by $1-e^{-D_0}$, is $O((1+B)e^{-cV})$.
\item If $r\le n/2$, then $V_{Q_g}(x)\ge V/2$, so $|\phi_{Q_g}|\le e^{-cV}$ on this arc. Each exceptional characteristic function differs from $e^{im\theta}$ by at most twice its mean vacancies, since a nonnegative integer has probability of being positive at most its mean. Consequently
\[
 \frac{e^{-D_0}|\phi_Q-\phi_P|}{1-e^{-D_0}}
 \le e^{-cV}\frac{2(u+v)}{D_0}
 \ll (1+sB)e^{-cV}.
\]
\end{itemize}
Both errors are arbitrarily small compared with $V^{-1/2}$ for sufficiently large $C$, by (5). Thus the same Fourier comparison gives strictness. Combining with Part I proves the first assertion of (1).

\section{A reservoir of intact blocks for bounded vacancies}

We now prove strict comparison when $n\ge C'd^3$ for all $k\ge4$. By §2 and the initial-range result it remains only to take $0\le s\le S$ for an absolute $S$, since $d^3/n\le1$. The perfect case follows from (2) by passage to the leading coefficient. Take $1\le s\le S$, increasing $C'$ so $q=M/d\ge2s$.

Write $L_d(y)=\sum_{j=0}^d\binom dj y^j/j!$. Reversing the block polynomial gives $y^d B_d(1/y)/d!=L_d(y)$. Put $b_i=[y^i]L_d(y)^q$ and $A(y)=y^m P_b(1/y)/(d!)^{m/d}$. For $1\le i\le s$, every monomial choice of total degree $i-1$ in the $q$ factors has at least $q-i+1$ unused factors in which we can add one unit with weight $d$. Each result has at most $i$ preimages, hence
\[
 b_{i-1}/b_i\le i/(d(q-i+1))\le 2s/M.
\]
Set $y_*=2s/M$. The coefficients of $L_d^{q-m/d}$ are bounded by the corresponding $b_i$, and the convolution therefore gives
\[
 \frac{[z^k]P}{[z^k]Q}
 =\frac{[y^s] A(y)L_d(y)^{q-m/d}}{b_s}
 \le\sum_{j=0}^s [y^j]A(y)\, y_*^j
 \le A(y_*).
\]
By (2) at $x=1/y_*\ge1/(6d)$ and $L_d(y)\le e^{dy}$ for $y\ge0$,
\[
 A(y_*)\le e^{-\eta r/d^3}L_d(y_*)^{m/d}
 \le\exp(-\eta r/d^3+rs/M)<1
\]
when $C'>2S/\eta$. This proves the asserted all-size comparison.

\Needspace{10\baselineskip}
\section*{Part IV. A quadratic threshold}
\setcounter{section}{0}
\renewcommand{\theHsection}{IV.\arabic{section}}
\renewcommand{\thesection}{IV.\arabic{section}}

Let $G$ be simple $d$-regular on $n=2M=2qd$ vertices, $d\ge2$, and write $P$ for its matching generating polynomial and $Q=B_d^q$ for the matching generating polynomial of $q$ disjoint copies of $K_{d,d}$.

\begin{rangeIV} There are absolute constants $C,C'>0$ such that
\[
 [z^k]P\le [z^k]Q
 \quad\text{for all integers }0\le k\le M-C\log^4(2+d^2/n),
\]
and for \emph{every} $0\le k\le M$ when $n\ge C'd^2$. In the asserted ranges, equality at $k\ge4$ holds only for the block union; the lower sizes are as in Part I. In particular the order cutoff here is quadratic rather than an unspecified function of $d$, as in Davies, Jenssen and Perkins, Theorem 3~\cite{ref1}.
\end{rangeIV}

As before let $r$ be the number of vertices outside exact $K_{d,d}$ components, and $D(x)=\log Q(x)-\log P(x)$. We may assume $r>0$. The new ingredient is the following estimate. For every fixed $L\ge1$ there is $c_L>0$ such that, for $U\ge1$,
\[
 D(x)\ge \min\left\{L,\frac{c_L r}{d^2 U^{27}}\right\}
 \qquad\left(x\ge\max\left\{\frac1{6d},\frac{2d}U\right\}\right).
 \tag{1}
\]

\section{Identify almost complete blocks}

Recall $W$ from (4) of Part III and let $T$ denote the number of triangles of $G$. Its low-activity argument gives, for $x\ge1/(6d)$,
\[
 D(x)\gg (W+dT)/d^4,\qquad D(x)\gg r/d^3.
 \tag{2}
\]
Put $\epsilon=1/32$. Call two disjoint $d$-sets $A,B$ a clean block if at most $\epsilon d$ of the $d^2$ possible edges between them are missing. Edges within either part or from the block to other vertices are allowed. A vertex of the block incident to no missing cross-part edge is called ideal: its full neighborhood is the opposite part by regularity. At most $2\epsilon d$ vertices per clean block are not ideal.

Distinct clean blocks are vertex-disjoint, identifying a block with its part swap. Indeed suppose $A\cap A'$ is nonempty for two blocks $(A,B)$ and $(A',B')$. A common vertex has at least $(1-\epsilon)d$ neighbors in each opposite part, so $|B\cap B'|\ge(1-2\epsilon)d$, and then $|A\cap A'|\ge(1-2\epsilon)d$ as well. If $b\in B\setminus B'$, it has at least $(1-3\epsilon)d$ neighbors in $A\cap A'$. These are incidences from $A'$ to outside $B'$, whose total number is at most $\epsilon d$. Thus $B=B'$ and likewise $A=A'$.

All but $O((W+dT)/d^2)$ vertices lie in clean blocks. To see this, for $a\in V(G)$ put $j_w=|N(a)\cap N(w)|$ and
\[
 R_a=\sum_w j_w(d-j_w).
\]
This counts quadruples $b,a,v,w$ with $v\in N(a)\cap N(w)$ and $b\in N(a)\setminus N(w)$. Those forming induced four-vertex paths contribute to $W$ with multiplicity at most two, as in Part III. Any remaining quadruple has $a\sim w$ (including the possibility $b=w$) or $b\sim v$, so is counted by an oriented triangle and at most $d$ choices of the remaining vertex. In particular $\sum_a R_a\le2W+12dT$.

Except for the asserted number of vertices, $R_a\le\epsilon d^2/2$ and $a$ is in fewer than $d/2$ triangles. For such $a$ set $B=N(a)$ and $A=\{w:j_w>d/2\}$. We have
\[
 \sum_w |j_w-d\mathbf1_{\{w\in A\}}|\le2R_a/d\le\epsilon d.
\]
Since $\sum_w j_w=d^2$ and $|A|$ is integral, $|A|=d$. If a member $w$ of $A$ lay in $B$, the edge $aw$ would already lie in more than $d/2$ triangles. Thus $A,B$ are disjoint and form a clean block containing $a$.

Now assume $D(x)<L$, as otherwise (1) holds. If the vertices not in clean blocks number at least $r/2$, (2) gives $D(x)\gg r/d^2$, as desired. Otherwise there are at least $r/(4d)$ clean blocks which are not exact components. Call their number $b_*$. In each such block regularity gives an edge incident to a block vertex but not between the two parts. Fix one such edge $ay$ per block, with $a\in A$ after interchanging parts. Then $y\in A$ or $y\notin A\cup B$.

\section{Small occupancy discrepancy controls vacancies}

Choose $\lambda\in[d/U,2d/U]$ with
\[
 \delta=\lambda D'(\lambda)\le D(x)/\log2\le L/\log2.
\]
Such a choice exists by monotonicity and integration in log activity. Use the probability measure on matchings $J$ proportional to $\lambda^{|J|}$, with free graph $H$ and free degrees $r_v$.

For a nonincreasing test $h$ on $\{0,\ldots,d-1\}$ denote the local slack of the deletion comparison at $H$ by
\[
 \mathcal E_h(H)=
 \sum_{uv\in E(H)}(r_u-r_v)(h_{r_v-1}-h_{r_u-1})
 +\sum_{(u,v,w)}(h_{r_u-2}-h_{r_u-1}),
 \tag{3}
\]
where the second sum is over ordered triangles of $H$. This is exactly the slack in the two local steps of (3) of Part I, before summing over the smaller matchings. Every term is nonnegative. For the solution $h$ of the two systems in §2 of Part II at activity $\lambda$, with $g_i=h_i-h_{i+1}$ and $c=d h_0$, the generating-function argument there gives
\[
 \delta=\frac{\lambda^2}{2(1+\lambda c)}\,\mathbb E\mathcal E_h(H).
 \tag{4}
\]

We need estimates when the degrees in (3) are bounded. The system for $h$ has positive entries in its solution and the diagonal in row $i$ is $d-i+\lambda i(i+1)$. Thus
\[
 h_i\ge\frac1{d-i+\lambda i(i+1)}\gg\frac1{d(i+1)^2}.
\]
The system for $g$ gives, in the same way,
\[
 g_i\gg \frac{1}{Ud(i+2)^4}\qquad(0\le i\le d-2),
\]
since its right side is $2\lambda h_{i+1}$ and its diagonal is at most a constant times $d(i+2)^2$. Also $1+\lambda c\le3d$: on one exact block, if $\nu$ is the mean number of vacancies on one side, equality in the occupancy relation gives $1+\lambda c=d/\nu$. The ratio of the one-vacancy to zero-vacancy probabilities is $d/\lambda\ge1/2$, so $\nu\ge1/3$. Consequently
\[
 \frac{\lambda^2 g_i}{2(1+\lambda c)}
 \gg\frac1{U^3(i+2)^4}.
 \tag{5}
\]

Let $I(H)$ count isolated free vertices. For $h^*(i)=\mathbf1_{\{i=0\}}$, the deletion sum gives the exact identity
\[
 d\,\mathbb E I(H)=\lambda\mathbb E\mathcal E_{h^*}(H).
\]
Indeed the right-hand comparison term $r(r-1)h^*(r-1)$ vanishes identically. Since $h-g_0 h^*$ is nonincreasing, (4)–(5) imply $\mathbb E I(H)\ll_L U^3$, using $\lambda/d\le2$.

For any fixed vertex $v$, the probability that it is free but not isolated in $H$ is at most $1/\lambda$: mark a free incident edge and insert it. The total probability of matchings covering $v$ is exactly $\lambda\mathbb E[\mathbf1_{\{v\text{ free}\}} r_v]$. Hence every specified set of at most $2d$ vertices contains $O_L(U^3)$ free vertices in expectation. There is an integer $K\ge1$, with $K\ll_L U^3$, such that for each chosen block and its edge $ay$, with probability at least $1/2$ the number of free vertices in each of $A\cup B,N(a),N(y)$ is at most $K$. This follows by the union bound and Markov's inequality, without any simultaneous event across blocks.

We may assume $d\ge16(K+4)$: if not, (2) already gives (1), after reducing $c_L$.

\section{Exposing the imbalance}

Fix one of the $b_*$ imperfect clean blocks. We compare weighted counts separately for this block. Begin with a matching satisfying the three bounds just obtained. If the counts of free vertices in $A$ and $B$ differ, leave it unchanged. If they are equal, perform one of the following operations:
\begin{itemize}
\item If a selected edge incident to $a$ or $y$ touches the block but does not go between $A$ and $B$, delete one such edge, using an arbitrary fixed priority.
\item Otherwise remove the selected edges incident to $a,y$, if any, and insert $ay$.
\end{itemize}

The first operation changes the difference of free counts by one or two in absolute value. In the second operation $a$ was free or internally matched to $B$, so the difference (free in $A$ minus free in $B$) decreases by one from the change at $a$. The same happens at $y$ if $y\in A$. If $y$ is outside the block, its previous matching edge cannot touch the block, by the first case. Thus the resulting matching is unbalanced in all cases.

Its weight is at least $1/(2d)$ of the starting weight: the size changes by at most one, and $1\le\lambda\le2d$ under the present lower bound on $d$ (take $K\ge U$ in §2). The three free counts remain at most $K+4$. There are $O((K+4)^2)$ possible preimages of any result. For a deletion we need a free neighbor of $a$ or $y$; for the insertion remove $ay$ and restore at most one previous partner at each endpoint, using vertices free in the result. Include also the identity possibility. Therefore the event of an unbalanced block with at most $K+4$ free vertices in it has probability
\[
 \gg\frac1{d(K+4)^2}.
\]

Now delete a matched edge between two ideal vertices of this block. There are at least $d/2$ choices: of the $d$ vertices in $A$, exclude its at most $\epsilon d$ nonideal vertices, at most $K+4$ free vertices, and at most $\epsilon d$ matched to nonideal vertices in $B$. Each deletion has weight factor $1/\lambda\ge1/(2d)$. Its two endpoints become free, adjacent, and have distinct free degrees at most $K+5$: their neighborhoods are exactly the opposite parts, and both free counts have increased by one. For any output there are at most $(K+6)^2$ preimages with marked deleted edge, by choosing a pair of free vertices in the block. We conclude that with probability
\[
 \gg\frac1{d(K+6)^4}
\]
there is a free edge of this block whose endpoint degrees differ and are at most $K+5$.

By (3)–(5) each such edge supplies at least a constant times $1/(U^3(K+6)^4)$ to the local slack including its prefactor in (4). Distinct blocks charge distinct edges, even when the events overlap. Summing yields
\[
 \delta\gg\frac{b_*}{d U^3(K+6)^8}
 \gg_L\frac{r}{d^2 U^{27}}.
\]
Our choice of $\lambda$ now proves (1).

\section{Consequences for coefficients}

For $k>1+n/12$ and $0<s=M-k$, tilt $Q$ to have mean $k$. As before $x\ge1/(6d)$. On one block the mean vacancies are $\nu=s/q$, the vacancy count $J$ has variance at most $\nu$, and $x=(d-\nu)/\mathbb E J^2$ by §4 of Part II. Therefore
\[
 x\ge d/(6(1+s)^2).
\]
Apply (1) with $U=12(1+s)^2$ and $L=1$. For $B=d^2/n$, $D_0=D(x)$ and $v=sr/n$ we obtain
\[
 v/D_0\ll (1+s)^{55}(1+B).
 \tag{6}
\]
If $r>n/2$ then also $1/D_0\ll (1+s)^{54}(1+B)$.

Now repeat §2 of Part III with $B=d^2/n$. The exceptional Taylor coefficients are bounded by $2v+v+D_0/\log2$ as before. By (6) the same truncation degree $J_0=\lceil C_1(\log(2+s)+\log(2+B))\rceil$ works with a larger absolute $C_1$. The normalized outer-arc error is now $O((1+s)^{55}(1+B)e^{-cV})$ in both cases $r>n/2$ and $r\le n/2$. The variance $V\ge s/18$ makes this error arbitrarily small compared to $V^{-1/2}$ for $s\ge C\log^4(2+B)$ with $C$ sufficiently large. The central relative error $O(J_0^2/\sqrt V+s^{-3})$ is also arbitrarily small there. This proves the first assertion, with smaller $k$ covered by Part I.

If $n\ge C'd^2$, the only remaining sizes have $0\le s\le S$ for an absolute $S$ independent of $C'\ge1$. For $s=0$ the perfect case follows by sending $x$ to infinity in (2). For $1\le s\le S$, increase $C'$ so $q\ge2s$, $x_*=M/(2s)\ge2d$, and apply §3 of Part III. With $L=2S+1$, (1) at $U=1$ gives
\[
 \frac{[z^k]P}{[z^k]Q}
 \le \exp(-D(x_*)+rs/M)
 \le \exp\left(-\min(L,c_L r/d^2)+rs/M\right)<1.
\]
Indeed $rs/M\le2S<L$, and $C'>2S/c_L$ suffices for the other comparison. This closes the all-size statement.

\Needspace{10\baselineskip}
\section*{Part V. Sparse perturbations of the block union}
\setcounter{section}{0}
\renewcommand{\theHsection}{V.\arabic{section}}
\renewcommand{\thesection}{V.\arabic{section}}

Let $H$ be the disjoint union of $q$ labeled copies of $K_{d,d}$, $M=qd$, and let $G$ be any simple $d$-regular graph on the same vertices. Write $R=|E(G)\setminus E(H)|=|E(H)\setminus E(G)|$. The following uses no bipartiteness assumption on $G$, and a new edge can join vertices in the same part of one block.

\begin{rangeV} Put $k=M-s$, $0\le s\le M/3$, with integral $s$. If
\[
 0< R/d\le\frac{1}{4096(1+s/q)},
 \tag{1}
\]
then $m_k(G)<m_k(H)$.
\end{rangeV}

\section{A uniform estimate for fixed insertions}

Write $m=m_k(H)$, and fix $h$ disjoint prescribed edges, not necessarily in $H$. In block $i$, their endpoints remove $a_i,b_i$ vertices of its two parts; $\sum_i(a_i+b_i)=2h$. The number of completions by $k-h$ edges of $H$ is at most
\[
 (\mathrm e/d)^h m.
 \tag{2}
\]
If $h>k$ there is nothing to prove. Otherwise, for fixed completion sizes $t_i$ in the blocks, $\sum_i t_i=k-h$, their number is
\[
 \prod_i \binom{d-a_i}{t_i}\binom{d-b_i}{t_i}t_i!.
\]
The two total deletion budgets $\sum_i a_i$ and $\sum_i b_i$ need not be $h$. To balance them without changing this product we give a direct interpolation proof below.

For each block put $c_i=(a_i+b_i)/2$, $j_i=d-c_i-t_i$, so $\sum_i j_i=s$. Since $\sum_i(a_i+b_i)=2h$, the number of odd $a_i+b_i$ is even. Round half of their $c_i$ up and half down, leaving integers unchanged; let $\ell_i$ denote the rounding and $\ell_i'=2c_i-\ell_i$ its opposite. Then $\sum_i\ell_i=\sum_i\ell_i'=h$. By log-concavity of $p\mapsto\binom p{t_i}$,
\[
 \binom{d-a_i}{t_i}\binom{d-b_i}{t_i}
 \le\binom{d-\ell_i}{t_i}\binom{d-\ell'_i}{t_i}.
\]
Cauchy–Schwarz over the vectors $(t_i)$ gives the geometric mean of the two balanced completion counts. For the first of these, writing $j_i'=d-\ell_i-t_i$ and $(d)_a=d(d-1)\cdots(d-a+1)$,
\[
 \sum_{\sum j_i'=s}\prod_i (d-\ell_i)!\frac{\binom{d-\ell_i}{j_i'}}{j_i'!}
 \le m\prod_i (d)_{\ell_i}^{-1}
 \le m(\mathrm e/d)^h.
\]
Here $m=(d!)^q\sum_{\sum j_i=s}\prod_i\binom d{j_i}/j_i!$; $(d)_a\ge(d!)^{a/d}\ge(d/\mathrm e)^a$ by comparing geometric means. The second count satisfies the same bound, proving (2).

\section{One inserted edge has a uniform loss}

Write $u=s/q$. A fixed edge of $H$ occurs in
\[
 A=\frac{k}{qd^2}\,m=\frac{1-u/d}{d}\,m
\]
matchings of size $k$, by edge transitivity. We claim that completions of any fixed edge outside $H$ by $k-1$ edges of $H$ number at most
\[
 A\left(1-\frac{1}{64(1+u)}\right).
 \tag{3}
\]

For a uniform $k$-matching in $H$, let $J_i$ be the number of vacant vertices on either side of block $i$, so $\sum_iJ_i=s$. Its probability mass is proportional to $\prod_i \binom d{J_i}/J_i!$, and $\mathbb E J_i=u$. If we remove one vertex from each side of block 1 and choose $k-1$ completing edges, the corresponding vacancy law on the reduced balanced blocks has density $(d-J_1)/(d-u)$ relative to the original law; this follows from the same factorial formula. Call this reduced law $\nu_1$, and write $\nu_2$ for the analogous reduction at block 2.

If the inserted edge joins two vertices in the same part of block 1, the ratio of completion counts to $A$, at completion size $t_1$ of this block, is
\[
 \frac{\binom{d-2}{t_1}\binom d{t_1}}{\binom{d-1}{t_1}^2}
 =\frac{d}{d-1}\frac{J_1}{J_1+1},\qquad J_1=d-1-t_1.
\]
The average under $\nu_1$ is at most $\frac{d}{d-1}\frac{u}{u+1}$ by concavity and $\mathbb E_{\nu_1}J_1\le u$. For $u\le d/3$, $d\ge3$, this gives a loss at least $1/(2(1+u))$. Condition (1) with $R\ge1$ ensures $d\ge3$.

Otherwise suppose the inserted edge joins blocks 1 and 2. At fixed completion sizes $t_i$ its completion count is exactly the geometric mean of the balanced counts with one internal deletion in block 1 or block 2. Thus the ratio to $A$ is the affinity $\sum_{\mathbf t}\sqrt{p(\mathbf t)p'(\mathbf t)}$ of their completion-size laws $p,p'$, where $p'$ is $p$ with blocks 1 and 2 exchanged. For $W=t_2-t_1$ we have under $p$
\[
 W=1+J_1-J_2,\qquad
 \mathbb E_p W=1-\frac{\mathbb E (J_1-J_2)^2}{2(d-u)}.
\]
The expectation on the right uses the original, symmetric law.

We have $\mathbb E (J_1-J_2)^2\le2u$. Indeed, condition on $J_1+J_2=\ell$. The conditional law of $J_1$ is the symmetric hypergeometric law with weights $\binom di\binom d{\ell-i}$ reweighted by $\binom\ell i$. The reweighting is nonincreasing in $|i-\ell/2|$, so it cannot increase the expected squared distance to $\ell/2$ (by opposite monotonicity, or by comparing two independent copies). The hypergeometric variance is $\ell(2d-\ell)/(4(2d-1))$, giving conditional second moment of $J_1-J_2$ at most $\ell$ (including zero for $\ell=0$). Average over $\ell$.

Hence $\mathbb E_p W\ge1/2$, $\mathbb E_{p'}W\le-1/2$, and
\[
 \mathbb E_p W^2=\mathbb E_{p'}W^2
 \le2+\frac{2d}{d-u}\mathbb E(J_1-J_2)^2\le2+6u.
\]
Cauchy–Schwarz applied to $W(\sqrt p-\sqrt{p'})(\sqrt p+\sqrt{p'})$ yields
\[
 1\le(\mathbb E_p W-\mathbb E_{p'}W)^2
 \le8(2+6u)\left(1-\sum_{\mathbf t}\sqrt{p(\mathbf t)p'(\mathbf t)}\right).
\]
This proves (3).

\section{Comparison}

Deleting the $R$ missing edges from $H$ destroys at least $RA-\binom R2(\mathrm e/d)^2 m$ matchings, by the first two inclusion-exclusion terms and (2). The matchings of $G$ using exactly one new edge number at most $RA(1-1/(64(1+u)))$ by (3), even if all missing edges are restored for their completions. Those using at least two new edges number at most
\[
 m\sum_{h\ge2}\binom Rh(\mathrm e/d)^h
 \le \tfrac12m(\mathrm e R/d)^2\exp(\mathrm e R/d).
\]
For $b=R/d$ this gives
\[
 \frac{m_k(H)-m_k(G)}m
 \ge\frac{b}{96(1+u)}-\frac{\mathrm e^2 b^2}{2}(1+\exp(\mathrm e b))>0
\]
under (1), as claimed.

\Needspace{10\baselineskip}
\section*{Part VI. A linear threshold and a bounded end window}
\setcounter{section}{0}
\renewcommand{\theHsection}{VI.\arabic{section}}
\renewcommand{\thesection}{VI.\arabic{section}}

Let $G$ be a simple $d$-regular graph on $n=2M=2qd$ vertices, $d\ge2$. Let $P$ count its matchings, $Q=B_d^q$ count those of $q$ copies of $K_{d,d}$, and $D(x)=\log Q(x)-\log P(x)$. We use the estimates of Parts I--V.

\begin{rangeVI} There is an absolute constant $C$ such that
\[
 [z^k]P\le [z^k]Q\qquad (0\le k\le M)
 \quad\text{whenever}\quad q\ge C\quad\text{or}\quad M-k\ge C .
\]
Within this range, equality for $k\ge4$ requires a block union. The perfect case separately follows from the evaluated bound and the strict discrepancy of Part III.
\end{rangeVI}

The point relative to Davies, Jenssen and Perkins, Theorem 3~\cite{ref1} is that the order threshold can be taken to be an absolute multiple of the degree. We do not specify the constant.

\section{A reduction to exceptionally small real discrepancy}

Suppose the result is false. By Part I we can select a sequence of non-block-unions with $k>1+n/12$, $k\ge4$, $s=M-k>0$, $[z^k]P\ge[z^k]Q$, and $\max(q,s)\to\infty$. Pass to a subsequence where either $s\to\infty$ or $s$ is fixed and $q\to\infty$. Write $H=1+s$. Call a quantity \emph{negligible} if multiplying it by any fixed power of $H$ gives a sequence tending to zero. This just means $o(1)$ for fixed $s$. All constants below are absolute unless otherwise indicated.

We show in either case that there exists a real $x$ with
\[
 x\ge \max\{1/(6d),2d/U\},\qquad U=12H^2,\qquad D(x)\text{ negligible}.
 \tag{1}
\]

\subsection{Case A. Unbounded vacancy count}

Choose the tilt $\mu_Q(x)=k$. The bounds on $x$ are from §4 of Part IV. If $D(x)$ were not negligible, on some subsequence $D(x)\ge H^{-a}$ for fixed $a>0$. Use the transfer argument with size parameter $H$ instead of $n$. For clarity, $s/18\le V_Q(x)\le s$. Put $v=s$ and $u=M-\mu_P(x)$, so $u\le 2s+D(x)/\log2$ by integrating in log activity on $[x/2,x]$ as in §2 of Part III. After padding the tilted Bernoulli lists with zeros to size $M$, all nonconstant Taylor coefficients of $\mathcal D(w)$ are bounded by $u+v$ using $1-p^j\le j(1-p)$. Thus the Taylor-degree cutoff $J=O_a(\log H)$ gives relative tail at most $H^{-3}$ on $|w|\le1/2$. The variance comparison, central Fourier estimate, and outer arc bound in §3 of Part II now apply verbatim: the central relative error is $O_a(\log^2 H/\sqrt s+H^{-3})$, and the outer error is exponentially small in $s$ against $1-e^{-D(x)}\gg H^{-a}$. This forces strict comparison, a contradiction.

\subsection{Case B. Fixed vacancy count and unbounded block count}

Define the reversed normalized polynomials
\[
\begin{gathered}
R(z)=\frac{(z/M)^M P(M/z)}{(d!)^q},\qquad S(z)=\frac{(z/M)^M Q(M/z)}{(d!)^q}= L_d(z/M)^q, \\
 L_d(y)=\sum_{j=0}^d\binom dj y^j/j!.
\end{gathered}
\]
For $z>0$, the ratio $R/S$ is nondecreasing and at most one by the occupancy comparison. On compact subsets of the complex plane, $L_d(z/M)=1+z/q+O(|z|^2/q^2)$ uniformly in $d$ by bounding the higher terms by the exponential series. Thus $S\to e^z$. Nonnegative coefficients give $|R(z)|\le R(|z|)\le e^{|z|}$, so pass to a subsequence converging locally uniformly to an entire $F$ (or use diagonal extraction of coefficients and the exponential bound on larger circles). The coefficient violation gives $[z^s]F\ge1/s!$, hence $F>0$ on the positive axis and $F(x)e^{-x}$ is nondecreasing and at most one.

Put $g=(\log F)'$ on the positive axis. We have $g\ge1$ and $g-1$ is integrable on $[1,\infty)$. Each $R$ has only nonpositive real zeros; writing its logarithmic derivative as a sum of $1/(x+\rho)$ for $\rho\ge0$, and passing to limits of derivatives gives
\[
 -g'(x)\ge -g'(1)/x^2\ge0\qquad(x\ge1).
\]
If $-g'(1)>0$, integration gives $g(x)-1\ge -g'(1)/x$, impossible. Also $0\le-g'(x)\le-g'(1)$ for $x\ge1$, so $g\equiv1$ there. Consequently $F(z)=a e^z$ identically, with $a\le1$ and $a\ge1$ by its coefficient of degree $s$. Hence $D(M)=\log(S(1)/R(1))\to0$. This proves (1) with $x=M$ on the extracted subsequence.

\section{An approximate partition at small discrepancy}

By (2) of Part III, $D(x)\gg r/d^3$ for $r>0$ the number of vertices outside exact block components. Thus $1/d$ is negligible. We claim there is a partition into $q$ pairs of $d$-sets with only $o(d^2)$ wrong edges, in the stronger sense that this count divided by $d^2$ is negligible. A wrong edge means an edge of $G$ not joining opposite classes in the partition. Here and below $q$ is unrestricted, so errors cannot simply be summed over $q$ pairs.

Use §1 of Part IV: if $T$ counts triangles and
\[
 R_a=\sum_w |N(a)\cap N(w)|\big(d-|N(a)\cap N(w)|\big),
\]
then $\sum_a R_a\le 2W+12dT$ and $(W+dT)/d^4\ll D(x)$. Let $\xi=\sqrt{D(x)}$. Call $a$ regular for this partition argument if $R_a\le\xi d^3$ and it belongs to at most $\xi d^2$ triangles. There are $O(\xi d)$ other vertices. For regular $a$ put $B_a=N(a)$ and $A_a=\{w:|N(a)\cap N(w)|>d/2\}$. As in Section~1 of Part IV,
\[
 \sum_w\big||N(a)\cap N(w)|-d\mathbf1_{w\in A_a}\big|\le 2 R_a/d.
 \tag{2}
\]
In particular $||A_a|-d|\le 2R_a/d^2$ and $\sum_{v\in B_a}(d-|N(v)\cap A_a|)\le 2R_a/d$.

On the regular vertices define $a\sim a'$ if $|B_a\cap B_{a'}|>d/2$. Such an intersection must in fact have size at least $d-O(\xi d)$. Indeed choose $v$ in it with $d-|N(v)\cap A_a|$ and $d-|N(v)\cap A_{a'}|$ both $O(\xi d)$ by averaging. Thus $|A_a\cap A_{a'}|\ge d-O(\xi d)$; (2) gives a $w$ in that intersection with $|N(w)\cap B_a|,|N(w)\cap B_{a'}|\ge d-O(\xi d)$, proving the assertion. Therefore $\sim$ is an equivalence relation for small enough $\xi$. Its class containing $a$ consists precisely of the regular vertices in $A_a$.

All but $O(\xi d)$ members of $B_a$ are regular vertices with $|N(v)\cap A_a|\ge 9d/10$, by (2). These belong to a single class, called the opposite class. It is independent of the choice of $a$ in its class by the large intersection just shown. The map is an involution: a typical such $v$ has a majority of its neighbors in the class of $a$, so its opposite is that class. There are no fixed points since $|A_a\cap B_a|\le4\xi d$ by counting triangles at $a$.

The \emph{sum} over classes of absolute deviations from size $d$ is $O(\xi d)$. In fact, for each regular $a$ the deviation of its class is at most $2R_a/d^2$ plus the number of exceptional vertices in $A_a$. Each exceptional vertex belongs to at most $2d$ sets $A_a$, since the sum of its common-neighbor counts over $a$ is $d^2$. Sum these bounds and divide by the minimum class size, at least $d/2$. Also the \emph{total} number of incidences from regular vertices to regular neighbors not in the opposite class is $O(\sum_a R_a/d^2)$: each such neighbor of $a$ lacks at least $d/10$ neighbors in $A_a$. Edges at exceptional vertices number $O(\xi d^2)$.

Since there are $2qd$ vertices and $O(\xi d)$ exceptional vertices, the number of regular classes is exactly $2q$ by integrality for sufficiently small $\xi$. Assign the exceptions and rebalance the classes, moving $O(\xi d)$ vertices in total. This proves the claim.

Select a partition with the \emph{minimum} possible number $R$ of wrong edges. Write $\pi(v)$ for its class and $\bar\imath$ for the opposite of class $i$. Put $A=R/d$ (a scalar, not a vertex set). We have
\[
 A/d\ \text{negligible},\qquad A\ge 1/(4096H), \tag{3}
\]
the latter by Theorem~V.1 and $s\le M/3$ eventually, since $1/d$ is negligible. For each $v$ write $f_v$ for the number of incident wrong edges; this is also the number of its missing neighbors in the opposite class. Then $\sum_v f_v=2R$.

\section{A typical matching at high activity}

Choose $\lambda\in[d/U,2d/U]$ with $\delta=\lambda D'(\lambda)\le D(x)/\log2$ as in §2 of Part IV. In particular $\delta$ is negligible, and $\lambda\ge1$ eventually. Use the Gibbs matching law of activity $\lambda$. Write $J$ for the matching, $F$ for its free vertices, and $h$ for its number of selected wrong edges. We record uniform estimates needed to handle high values of $f_v$.

\begin{enumerate}
\item $\mathbb E h\le C_0 A$ for an absolute $C_0$. By (2) of Part V, each fixed $j$-set of wrong edges has completions using only correct edges of total weight at most $(\mathrm e/d)^j Q(\lambda)$ (sum over matching sizes). Thus $\Pr(h=j)\le e^{D(\lambda)}(\mathrm e A)^j/j!$. For $A\le1$ the expectation bound follows by summing, and for $A>1$ split at $j=2\mathrm e^2 A$, after which the displayed bound decays at least geometrically by $j!\ge(j/\mathrm e)^j$.
\item The expected number of isolated free vertices is negligible by (4)–(5) and the indicator-test identity of Part IV, since $U$ is polynomial in $H$. Thus any fixed set $S$ of at most $2d$ vertices has $\mathbb E|S\cap F|\le 2U+o(1)$, and
\[
 \mathbb E\sum_{v\in F} f_v\le 2R/\lambda+d\,\mathbb E(\#\text{isolated free vertices}).
 \tag{4}
\]
In particular this last expectation divided by either $R$ or $d$ is negligible, by (3).
\item Even conditional on a specified edge being selected, the expected free count on such a fixed set is at most $2U+o(1)+2$. Indeed the conditional law away from the endpoints is that on the graph with the two endpoints deleted. Deleting one vertex permits a coupling that changes the free status of at most one vertex among the remaining vertices. To prove this by induction, first choose the deleted vertex's matching status in the larger graph. If free, use the same matching on the smaller graph. If matched to $w$, couple the remaining law on the graph minus both vertices to the law minus just the first vertex, by the inductive assertion for deletion of $w$. If $w$ is free in the latter matching, this coupling uses identical matchings away from $w$ and only $w$ changes status; if matched, $w$ itself is covered in both outcomes. The smaller-graph marginal is correct in each mixture case. Apply twice; conditional on an edge, its two endpoints themselves are covered.
\end{enumerate}

Hereafter choose absolute constants in the following order. Take $C_2$ large enough that $\Pr(h>C_2 A)<1/100$. Put $\gamma=10^{-4}$. Choose a threshold $\epsilon\le\gamma/(1+C_2)$ and call $B=\{v:f_v>\epsilon d\}$ the set of bad vertices. The threshold can be chosen from a \emph{fixed finite} dyadic list so that
\[
 \epsilon |B|\le \gamma A,\qquad |B|\le C_3 A.
 \tag{5}
\]
Indeed the sum of $\epsilon |B|$ over any descending dyadic list is at most $2\sum_v f_v/d=4A$, so a list of length greater than $4/\gamma$ suffices. Here $C_3$ is twice the reciprocal of the smallest threshold in that list. In particular $|B|/d$ is negligible. Call vertices outside $B$ good.

A candidate is any edge which is wrong or touches $B$. There are at most $(1+C_3)R$ candidates. Write $Y_v=|N(v)\cap F|$. Choose an integer $K=\lceil C_4 U\rceil$, with a sufficiently large absolute constant $C_4$ depending only on the previous constants. With probability at least $3/4$ all of the following properties hold for sufficiently late terms of the sequence:
\begin{itemize}
\item $h\le C_2 A$, $\sum_{v\in F}f_v\le\gamma\min(d,R)$ and $\sum_{v\in B}Y_v\le\gamma\min(d,R)$.
\item At most $\gamma R$ candidates $xy$ fail these local bounds: $Y_x,Y_y\le K$ and, for each matched endpoint, the block containing its partner has at most $K$ free vertices. A block means a pair of opposite classes.
\item At most $\gamma A/4$ bad vertices have more than $d/4$ neighbors $v$ with $Y_v>K$.
\end{itemize}

For the first bullet use (4), $\mathbb E\sum_{v\in B}Y_v=O(U|B|)$ and Markov's inequality. For the second, each candidate fails with probability $O(U/K)$, including the partner condition by conditioning separately on each possible selected edge at that endpoint and using item 3. For the last, the expected number of exceptional bad vertices there is $O(|B|U/K)$. These bounds give the claimed probability by a union bound and (3), (5).

\subsection{Few selected edges have both endpoints bad}

On this event we can further impose that at most $\gamma A$ selected edges have both ends bad, retaining probability at least $1/2$. Suppose instead there are more. There are at least $\gamma A/2$ such edges $ab$ with neither endpoint exceptional in the last bullet. For each, choose a neighbor $x$ of $a$ and a neighbor $y$ of $b$, both good and matched to good partners $x',y'$ in distinct matching edges, with $Y_x,Y_y\le K$. There are $\gg d^2$ choices: for each endpoint exclude at most $d/4$ high-$Y$ neighbors, at most $2|B|$ bad or bad-partner vertices, at most $\gamma d$ free neighbors by the first bullet, and the two vertices of any previously chosen matching edge. Replace $ab,xx',yy'$ by $ax,by$. The weight changes by $1/\lambda\ge1/(2d)$. For any resulting matching there are at most $O(|B|^2(K+2)^2)$ preimages with choices: choose $a,b$, read off $x,y$ from their new partners, and choose the two former partners among free neighbors of $x,y$. Their free-neighbor counts have risen by at most two. Consequently the probability of these exceptions is
\[
 O\!\left(\frac{|B|^2(K+2)^2}{A d}\right)=o(1)
\]
by (3), (5). Call the retained matchings typical.

\section{Many edges can change a block imbalance}

For a typical $J$, reassign each bad vertex matched to a good vertex to the class opposite its partner's original class. All other vertices keep their class. Call the resulting assignment $\chi$. It need not have equal class sizes, but it has at least $R/5$ incompatible edges (edges between classes not opposite in $\chi$). To see this, let $R'$ denote their number. Every class still has size at least $d/2$. If one class is short of $d$ by $j>0$, each vertex in the opposite class has at least $j$ incompatible incident edges. Summing over deficient classes bounds the total deficiency by $4R'/d$. Rebalancing therefore costs at most $4R'$ additional incompatible edges, so the minimality of $R$ implies $R\le5R'$.

Every incompatible edge is a candidate. We discard:
\begin{itemize}
\item All incompatible edges touching a free vertex or a vertex matched to a bad vertex. Each such vertex retained its original class. For originally wrong edges the number discarded is at most $\sum_{v\in F}f_v+\epsilon d|B|+2\gamma A d$, counting good partners of bad vertices and the endpoints of bad-bad matching edges. Any other incompatible edge discarded here must touch a reassigned bad vertex, adding at most $\sum_{v\in B}Y_v+|B|^2$.
\item Candidates touching a good vertex matched to a good vertex by a wrong edge. There are at most $2h(\epsilon d+|B|)$ of these.
\item Candidates failing the second bullet of §3.
\end{itemize}

These costs together are less than $R/10$ eventually, by the choices of constants and $|B|^2/R\le C_3^2 A/d\to0$. Thus at least $R/10$ incompatible edges $xy$ survive. Both endpoints have good partners $x',y'$ and
\[
 \chi(x)=\overline{\pi(x')},\qquad \chi(y)=\overline{\pi(y')}.
\]
Indeed this follows by the assignment rule for bad vertices, and from the second discard for good vertices. The edge $xy$ is not selected: if it were, its two endpoints would be good and it would be a correct matching edge. Therefore $x',y'$ are distinct and lie in classes which are not opposite. Replace $xx',yy'$ by $xy$. This frees $x',y'$ and changes the difference of free counts between the two parts of at least one of their blocks by a nonzero amount.

Let $\mathcal B$ be the event that some block with at most $K+2$ free vertices has unequal free counts, and also
\[
 h\le C_2 A+1,\qquad \sum_{v\in F} f_v\le (\gamma+2\epsilon)d .
\]
For each switch either its starting matching or its ending matching is in $\mathcal B$, by the local bounds on the partner blocks and the goodness of $x',y'$. If $\Pr(\mathcal B)<1/4$, a set of typical starts of probability at least $1/4$ has all its indicated switches ending in $\mathcal B$. The switches cost weight factor $1/\lambda\ge1/(2d)$. Each output has at most
\[
 O((1+A)(K+2)^2)
\]
preimages with choices: choose a selected candidate edge (at most $h+|B|$), then choose the former partners among the free neighbors of its endpoints. Because both new free-neighbor counts are at most $K+2$, this bound holds without assumptions on the other vertices. Hence, including the alternative $\Pr(\mathcal B)\ge1/4$,
\[
 \Pr(\mathcal B)\gg \frac{A}{(1+A)(K+2)^2}\gg \frac{1}{H(K+2)^2}.
 \tag{6}
\]

\section{Detect the imbalance}

For each matching in $\mathcal B$, fix one witnessing block. At most $2\sum_{v\in F}f_v$ vertices in the whole graph have adjacency to the current free set different from that prescribed by the original partition, by counting at each free vertex its missing and wrong incidences. In the chosen block there are at least $d/2$ correct selected edges neither of whose endpoints has such a discrepancy. Indeed at most $K+2$ vertices of one part are free, at most $2h$ are on wrong edges, and at most $2(\gamma+2\epsilon)d$ edges are spoiled by a discrepancy. Use (3) and $K/d\to0$.

Delete one of those correct matching edges. Its endpoints become a free edge whose degrees differ and are at most $K+3$: each sees the former free vertices in the opposite part and its former partner. Counting these operations by the output together with a marked free edge is injective, as inserting the marked edge recovers the matching. Each deletion has weight factor $1/\lambda\ge1/(2d)$. Consequently the expected number of such free edges is at least $\Pr(\mathcal B)/4$.

By (3)–(5) of Part IV, each such edge contributes at least an absolute constant times $1/(U^3(K+4)^4)$ to the slack including its prefactor in $\delta=\lambda D'(\lambda)$. Thus (6) gives
\[
 \delta\gg\frac{1}{H U^3(K+4)^6}.
\]
This contradicts negligibility, since $K=O(U)$ and $U=12H^2$. The assumed sequence cannot exist, proving the theorem.

\Needspace{10\baselineskip}
\section*{Part VII. Bounded block count and bounded vacancies}
\setcounter{section}{0}
\renewcommand{\theHsection}{VII.\arabic{section}}
\renewcommand{\thesection}{VII.\arabic{section}}

Use the notation of Part VI. If the theorem fails, then by that result, after passing to a subsequence, $q$ and $s=M-k$ are fixed positive integers, $M=qd$, $d\to\infty$, and $[z^k]P\ge[z^k]Q$ for non-block-unions. Here $P$ counts matchings in $G$ and $Q=B_d^q$ counts those of the block union. We may exclude the perfect endpoint $s=0$ by strict discrepancy as in Part III. We will prove
\[
 D(M):=\log Q(M)-\log P(M)\longrightarrow 0
 \tag{1}
\]
on a subsequence. This is exactly the small-discrepancy hypothesis (1) of Part VI when $s$ is fixed, with $x=M$; \emph{its §§2–5 do not require $q\to\infty$}. They then give a contradiction.

Write
\[
 R(z)=\frac{(z/M)^M P(M/z)}{(d!)^q},\quad
 S_d(z)=\frac{(z/M)^M Q(M/z)}{(d!)^q}
       =\left(\sum_{j=0}^d\binom dj\frac{(z/M)^j}{j!}\right)^q.
\]
We have $0\le R(z)\le S_d(z)$ for real $z>0$, and $[z^s]R\ge[z^s]S_d$. Locally uniformly in the complex plane,
\[
 S_d(z)\longrightarrow S(z)=\left(\sum_{j\ge0}\frac{(z/q)^j}{(j!)^2}\right)^q,
\]
by coefficient convergence and domination on each fixed disk. In particular $D(M)=\log(S_d(1)/R(1))=O_{q,s}(1)$ since $R(1)\ge[z^s]S_d\to[z^s]S>0$.

\section{Find a scale with small local slack}

The occupancy inequality makes $D$ nonnegative and nondecreasing. Integrating its derivative in log activity over $[d^{-1/2},d^{-1/4}]$ gives an activity $\lambda$ in this interval at which
\[
 \delta=\lambda D'(\lambda)=o(1).
\]
Put $\tau=\sqrt{d/\lambda}$, so $d^{5/8}\le\tau\le d^{3/4}$. For the Gibbs matching at activity $\lambda$, let $H$ be its induced free graph, and $r_u$ the free degree of $u$ in $H$. All estimates in this section are uniform on that activity interval. Constants may depend on the fixed $q$.

For every vertex, also in graphs obtained by at most five vertex deletions from $G$, the free probability is $(1+o(1))\tau/d$. Indeed in any such graph $F$, let $p_-,p_+$ be the extreme free probabilities. At $v$ the reciprocal free probability is
\[
 1+\lambda\sum_{u\sim v}\Pr_{F-v}(u\text{ free}).
\]
By the one-deletion coupling in §3 of Part VI, the sum differs by at most one from the sum of the corresponding probabilities in $F$. Degrees are between $d-5$ and $d$. At a maximizer of the free probability the sum is at least $(d-5)p_--1\ge d p_--6$. At a minimizer it is at most $d p_++1$. Thus
\[
 p_-(1+\lambda)+\lambda d p_-p_+\ge1,\qquad
 p_+(1-6\lambda)+\lambda d p_-p_+\le1.
\]
Consequently $p_+/p_-\le (1+\lambda)/(1-6\lambda)=1+o(1)$ and $\lambda d p_-p_+=1+o(1)$, as asserted. This applies also to an exact block.

We may ignore the event that some free degree exceeds $8\tau$ at a superpolynomially small probability cost. For the number $Y$ of free neighbors of a specified vertex, the falling factorial moments satisfy
\[
 \mathbb E(Y)_{\underline \ell}\le\prod_{i=0}^{\ell-1}(2\tau+i).
\]
Indeed after prescribing that any $i$ neighbors are free the remaining matching law is on the graph with those vertices deleted; the expected number of further free neighbors is at most the original mean plus $i$ by the coupling. With $\ell=\lfloor\tau\rfloor$ this bounds $\Pr(Y>8\tau)$ by $(3/7)^\ell$ for large $d$. Take a union bound over $n=O_q(d)$ vertices.

\subsection{A lower bound on the deletion-test slopes}

Use the systems for $h_i,g_i=h_i-h_{i+1}$ in §2 of Part II at $x=\lambda$. Put $b_i=1+\lambda(\tau+i)$. We claim
\[
 h_i\ge \frac1{3b_i},\qquad
 g_i\ge \frac{\lambda}{18 b_i^2}.
\]
For the first system apply its left-side operator to $b_i^{-1}$. Its diagonal killing term is at most $2$, the backward difference term is nonpositive, and the forward difference term is at most $d\lambda/b_i^2\le1$. The minimum principle proves the first assertion. For the second system apply its operator to $\lambda/b_i^2$. The corresponding bounds are $4\lambda/b_i$, zero as an upper bound, and $2d\lambda^2/b_i^3\le 2\lambda/b_i$. Its right side $2\lambda h_{i+1}$ is at least $\lambda/(3b_i)$ as $b_{i+1}\le2b_i$. This proves the second assertion, also at the endpoints where differences with zero multipliers are omitted.

In particular $g_i\gg1/d$ for $i\le8\tau$ in range. As in §2 of Part IV $1+\lambda c=d/\nu$, where $\nu$ is the mean number of vacancies per side on an exact block; here $\nu\sim\tau$ by the free-probability estimate. Using the exact slack identity (3)–(4) of Part IV, and discarding the exceptional high-degree event (all counts in brackets are polynomially bounded), we obtain
\[
 o(1)=\delta\ \ge\
 c_0\tau^{-3}\mathbb E\left[
 \sum_{uv\in E(H)}(r_u-r_v)^2+T(H)
 \right]-o(1)
 \tag{2}
\]
for some constant $c_0>0$, because $\lambda^2\tau/d^2=1/\tau^3$. Here $T$ counts triangles. Prescribing the three vertices of a triangle to be free has probability at least a constant times $(\tau/d)^3$ by successive conditioning. Thus $T(G)=o(d^3)$.

\section{A random pair switch detects neighborhood disagreement}

Fix an edge $uv$ and condition on $u,v$ being free. The residual matching is on $F=G-\{u,v\}$. Put $\sigma_a=\mathbf1_{\{a\sim u\}}-\mathbf1_{\{a\sim v\}}$ and $Y=\sum_{a\in V(F)}\sigma_a\mathbf1_{\{a\text{ free}\}}$, so $r_u-r_v=Y$.

Partition the vertices of $F$ uniformly into pairs, and independently declare each pair active with probability $1/2$. Hold these choices fixed for the moment. Whenever an active pair $\{a,b\}$ has one free member and the other matched to a common neighbor $z$ in an inactive pair, interchange its two members in the matching edge to $z$. These switches are independent involutions in the following sense: their eligible pairs and the associated $z$'s are unchanged by any of the switches, and distinct eligible pairs have distinct matched partners in inactive pairs. Their orbits have uniform conditional law because sizes are unchanged. Conditional on an orbit, the variance of $Y$ is therefore one quarter of the sum of $(\sigma_a-\sigma_b)^2$ over the eligible pairs.

Average this lower bound for the second moment over both the matching and the random pairing. For each ordered triple of distinct vertices $a,b,z$ with $z$ adjacent in $F$ to both $a$ and $b$, the probability that $\{a,b\}$ forms an active pair and $z$ belongs to an inactive pair is $1/(4(n-3))$. Independently, the event that $a$ is free and $bz$ is matched has probability $\lambda\Pr_F(a,b,z\text{ free})\gg\lambda(\tau/d)^3=\tau/d^2$, by the insertion bijection and the free-probability estimates after the first two deletions. Each eligible pair has only one such orientation. Thus
\[
 \mathbb E(Y^2\mid u,v\text{ free})\gg_q
 \frac{\tau}{d^3}
 \sum_{z\in V(F)}\ \sum_{a,b\in N_F(z)}(\sigma_a-\sigma_b)^2 .
\]
Undoing the conditioning costs a factor comparable to $(\tau/d)^2$. Summing over $uv$ and using (2) shows that these triple sums over all edges total $o(d^5)$. Replacing $F$ by $G$ in the triple sums changes this by at most $O_q(d^4)$: for each edge at most $O(d^2)$ triples meet its endpoints and each summand is at most four.

Let $A$ be the adjacency matrix of $G$ and use the two-endpoint definition of $\sigma=A(e_u-e_v)$ on all vertices now. The resulting unrestricted sum is exactly
\[
 2\sum_{uv\in E(G)}\sigma^{\mathsf T}(d^2 I-A^2)\sigma
 =2\operatorname{tr}\left(A^2(d^2 I-A^2)(dI-A)\right)=o(d^5).
\]
The first identity follows by expanding the inner squares, the second by summing the edge Laplacians. All eigenvalue contributions are nonnegative. It follows that
\[
 \operatorname{tr}\left(A^2(d^2 I-A^2)\right)=o(d^4).
\]
Indeed for eigenvalues at most $(1-\epsilon)d$ bound the contributions by the previous trace divided by $\epsilon d$ (up to the factor two). For the rest use $d^2-\lambda_i^2\le2\epsilon d^2$ and $\sum_i\lambda_i^2=nd=O_q(d^2)$, then send $\epsilon$ to zero.

The last trace is precisely $\sum_a R_a$ from §2 of Part VI, since $(A^2)_{aw}$ counts common neighbors. Together with $T(G)=o(d^3)$ this proves the two inputs of that partition argument, taking $\xi=\sqrt{d^{-4}\sum_a R_a+d^{-3}T(G)}$. If this is zero, every positive common-neighbor count equals $d$ and there are no triangles, giving the block union directly. We therefore obtain a partition into $q$ pairs of $d$-sets with $R_*=o(d^2)$ wrong edges.

\section{Profiles after exposing exceptional incidences}

Select as bad all vertices with more than $\epsilon_d d$ wrong incidences, where $\epsilon_d\to0$ sufficiently slowly that the number of bad vertices is $o(d)$ (for instance $\epsilon_d=\sqrt{R_*/d^2}+d^{-1/2}$). All remaining vertices are called good. For each matching expose the set $X$ of its edges which are wrong or incident with any bad vertex. This is an exact partition of the matchings by the value of $X$.

We may restrict to $X$ containing at most $h_d=\lceil\sqrt{R_*+d}\rceil=o(d)$ wrong edges, at cost $o(1)$ in $[z^s]R$. Indeed by the fixed-insertion estimate (2) of Part V, the ratio of the omitted matching count to $[z^k]Q$ is at most
\[
 \sum_{j>h_d}\binom{R_*}{j}(\mathrm e/d)^j=o(1),
\]
since $\mathrm e^2 R_*/(d h_d)\to0$. Here one prescribes just the wrong edges; completions use only edges of the original block union. For retained $X$, $|X|=o(d)$ uniformly, since each additional exposed edge touches a bad vertex.

On deleting bad vertices and the endpoints of $X$, the unexposed choices are arbitrary matchings in $q$ independent bipartite graphs: the allowed correct edges of $G$ between remaining good vertices within each block. Let the two sizes in block $i$ be $m_i,m_i+\ell_i$, with $\ell_i\ge0$ and $m_i=d-o(d)$. Each remaining vertex misses at most $\epsilon_d d=o(d)$ vertices of its opposite part. Let $h$ be the number of bad vertices not covered by $X$. If the completion in block $i$ has $m_i-j_i$ edges, the total number of vacancies is $h+\sum_i\ell_i+2\sum_i j_i$. Thus
\[
 s_0=(h+\sum_i\ell_i)/2
\]
is an integer and only patterns with $s_0\le s$ matter to the required coefficient. We now retain just these patterns; in particular $\ell_i,h\le2s$.

\subsection{Near-complete bipartite counting lemma}

In any one of the residual bipartite graphs, suppress the block index and let $c_j$ be the number of matchings of size $m-j$. For fixed $j\ge0$, uniformly over the retained patterns,
\[
 c_j/c_0=(1+o(1))\,\frac{d^j\ell!}{j!(j+\ell)!}.
 \tag{3}
\]
Indeed the smaller part can be saturated by Hall's theorem: small subsets have more than half the larger part as neighbors, and a subset of the smaller part of size greater than half has the whole larger part as neighbors, for large $d$. For $j\ge1$ consider a uniform matching counted by $c_j$, with the smaller part called left. Even conditional on the right vacant set, any specified left vertex is vacant with probability $O_j(1/d)$. If vacant, it can replace the partner of any of its $d-o(d)$ matched neighbors on the right, with at most $j$ inverse choices (the former partner is free). This operation preserves the right vacant set. Each of the $j+\ell$ vacant right vertices has at most $o(d)$ nonneighbors in the left part, so the mean number of available edges joining two vacancies is $j(j+\ell)-o(1)$. Marking an added edge gives
\[
 (m-j+1)c_{j-1}=(j(j+\ell)-o(1))c_j,
\]
proving (3).

\section{Compare the limiting vacancy profiles}

The contribution of a retained pattern $X$ to $R(z)$ is
\[
 w_X z^{s_0}\prod_{i=1}^q\sum_{j=0}^{m_i}
   \frac{c_{i,j}}{c_{i,0}}\left(\frac zM\right)^j,\qquad
 w_X=M^{-s_0}\frac{\prod_i c_{i,0}}{(d!)^q}.
\]
Group by the finitely many types $(h,\boldsymbol\ell)$ with $s_0\le s$. Their sums of $w_X$ are bounded by $R(1)\le e$ and we may pass to a subsequence on which they converge, say to $w_{h,\boldsymbol\ell}\ge0$. By (3), the retained part converges coefficientwise to
\[
 F(z)=\sum_{h,\boldsymbol\ell} w_{h,\boldsymbol\ell}\,
 z^{s_0}\prod_{i=1}^q \sum_{j\ge0}
          \frac{\ell_i!}{j!(j+\ell_i)!}(z/q)^j .
 \tag{4}
\]
For each real $z>0$, $F(z)\le S(z)$ by applying the evaluated bound to every finite truncation and using nonnegativity. The discarded part has coefficient of degree $s$ tending to zero, so $[z^s]F\ge[z^s]S$.

For nonnegative integers $\ell$ write
\[
 I_\ell(2t)=\sum_{j\ge0}\frac{t^{2j+\ell}}{j!(j+\ell)!}.
\]
For fixed $\ell$, $I_\ell(2t)/I_0(2t)\to1$ as $t\to+\infty$: by multiplying the two exponential series for $e^{t e^{i\theta}}e^{t e^{-i\theta}}$, the ratio is the expectation of $\cos(\ell\theta)$ under density proportional to $e^{2t\cos\theta}$ on $[-\pi,\pi]$, which concentrates at zero. Put
\[
 a_{h,\boldsymbol\ell}=q^{\sum_i\ell_i/2}\left(\prod_i\ell_i!\right)w_{h,\boldsymbol\ell}.
\]
Formula (4) is the sum of $a_{h,\boldsymbol\ell} z^{h/2}\prod_i I_{\ell_i}(2\sqrt{z/q})$, while $S(z)=I_0(2\sqrt{z/q})^q$. Comparing at large positive $z$ shows that every $h>0$ amplitude vanishes and
\[
 \sum_{\boldsymbol\ell}a_{0,\boldsymbol\ell}\le1.
 \tag{5}
\]

For $h=0$ put $p=\sum_i\ell_i/2$. If $\boldsymbol\ell\ne0$, then
\[
 [z^s]\prod_i I_{\ell_i}(2\sqrt{z/q})<[z^s]S .
 \tag{6}
\]
Choose integers $a_i,b_i\ge0$ with $a_i+b_i=\ell_i$ and $\sum_i a_i=\sum_i b_i=p$, possible by distributing half the units to either list. After removing the factor $q^{-s}$, the left side is
\[
 \sum_{\sum j_i=s-p}\prod_i\frac1{j_i!(j_i+\ell_i)!}
 \le \sum_{\sum j_i=s-p}\prod_i\frac1{(j_i+a_i)!(j_i+b_i)!}.
\]
This uses log-convexity of factorials. Cauchy–Schwarz bounds the last sum by the geometric mean of the two sums of squared reciprocal products. Each is bounded by $\sum_{\sum j_i'=s}\prod_i(j_i'!)^{-2}$ by shifting the indices. If $q\ge2$ this is strict, since some $a_i>0$ excludes every composition with $j_i'=0$ and all $s$ units in a different part. If $q=1$, then $a_1=b_1=p>0$ so the factorial inequality is strict instead. This proves (6).

Since $[z^s]S>0$, (5)–(6) and $[z^s]F\ge[z^s]S$ force $a_{0,\mathbf0}=1$ and all other amplitudes zero. Thus $F=S$ identically. Nonnegative truncations now give $\liminf R(1)\ge F(1)=S(1)$, and $R(1)\le S_d(1)\to S(1)$. This proves (1) and completes the reduction to §§2–5 of Part VI, a contradiction.

To conclude Theorem~A, Part I covers $k\le1+n/12$ with the stated
equality cases. For larger $k$ the perfect case $s=0$ follows from
(2) of Part III by taking the leading coefficient. Parts VI and VII
exclude an unbounded sequence of remaining violations, including
ties for graphs other than the block union.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean theorem \texttt{upper\_matching} verifies the absolute cutoff for divisible orders, including the equality cases at every matching size. The threshold in Theorem~A is existential. Lean also verifies the conclusions of Theorems~I.1--VI.1. In Part~I the coefficient comparison does not require $2d$ to divide $n$. In Parts~II--IV and~VI, the formal proof deduces the ranges from the absolute cutoff, so it does not reproduce the intermediate estimates of the paper. The perfect matching inequality at every divisible order follows by taking disjoint copies.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R552-LEAN-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/graphs-and-algorithms/r552-upper-matching-catalan-range/ABSOLUTE.md}{archived version}~\cite{Archive}
describe the formal results. The accompanying package contains 247 Lean source files.

\kiwideclarations{Archive}{the absolute cutoff, the equality cases and the six ranges}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}